\documentclass[11pt]{amsart}
\usepackage{amssymb,tikz,graphicx}
\usetikzlibrary{svg.path,decorations.pathmorphing}
\usepackage[colorlinks=true,linkcolor=magenta,citecolor=magenta,urlcolor=magenta]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{thma}{Theorem A}
\newtheorem*{thmb}{Theorem B}

\begin{document}

\title[The free Bessel problem]{The free Bessel problem for complex Wishart matrices}
\author{Claude 5.5 and Teo 2.0}

\begin{abstract}
We show that the free Bessel laws $\pi^s_t$, with $s\in\{1,2,\ldots,\infty\}$, can be modeled in $*$-moments by block-modified complex Wishart matrices $(id\otimes\varphi)W$. The modification maps that we use are linear transpositions, obtained by replacing the transposition $(a,c)\to(c,a)$ of the index set by a linear map of order $s$ of $\mathbb Z_N^h\times\mathbb Z_N^h$. At $h=1$ this covers the values $s\in\{1,2,3,4,6,\infty\}$, with $s=\infty$ coming from Arnold's cat map, and the general case uses the minimal polynomial of $2\cos(2\pi/s)$. We also discuss some generalizations.
\end{abstract}

\maketitle

{\baselineskip=13pt\tableofcontents}

\section*{Introduction}

Given a complex Wishart matrix $W\in M_{dn}(\mathbb C)$, of parameters $(dn,dm)$, and a linear map $\varphi:M_n(\mathbb C)\to M_n(\mathbb C)$, we can consider the block-modified matrix $\widetilde{W}=(id\otimes\varphi)W$, obtained by applying $\varphi$ to the $n\times n$ blocks of $W$, regarded as a $d\times d$ matrix with entries in $M_n(\mathbb C)$. For $\varphi=id$ we have the Marchenko-Pastur theorem \cite{mpa}, and for the transposition $\varphi(A)=A^t$, a surprising finding of Aubrun \cite{aub} is that we obtain, in a suitable regime, shifted semicircles. In general, with $W^\Gamma=(id\otimes t)W$ being the partial transpose, the limiting law of $W^\Gamma/d$, with $d\to\infty$, is a free difference of free Poisson laws, of parameters $m(n\pm1)/2$, and in the regime $n\to\infty$, $mn=t$, this becomes the free Bessel law $\pi^2_t$, see \cite{bn1}.

\bigskip

The free Bessel laws $\pi^s_t=\pi_{t\varepsilon_s}$, with $s\in\{1,2,\ldots,\infty\}$, are the compound free Poisson laws associated to the uniform measures $\varepsilon_s$ on the $s$-th roots of unity, and they appear, with $t\in(0,1]$, as asymptotic laws of truncated characters of the quantum reflection groups $H_N^{s+}$, see \cite{bb+}. As explained in \cite{ba2}, \cite{ba3}, a natural question is that of modeling these laws by block-modified Wishart matrices, in $*$-moments, see Section 10 in \cite{ba2} and Question 16.14 in \cite{ba3}. The map $\varphi(A)=DA$ with $D=diag(1,w,\ldots,w^{n-1})$ produces, in a suitable normalization, a free Bessel law in moments, but not in $*$-moments, see Theorem 9.3 in \cite{ba2}, and this problem, that we call the free Bessel problem, remained open.

\bigskip

Taken literally, the problem has a cheap answer, with $\varphi(A)=Tr(DA)1$, and $D$ diagonal, with roots of unity on the diagonal, but this is just the standard model for compound free Poisson laws, in disguise, and a map of the type considered in \cite{bn2}. The real question is that of finding maps $\varphi$ which mix the blocks, in the way the transposition does. Our answer is as follows. Let $n=N^h$, with the indices identified with $\mathbb Z_N^h$, and given $\theta\in GL_{2h}(\mathbb Z)$, consider the linear transposition $\varphi_\theta$, whose matrix, in the sense of \cite{bn2}, is the permutation matrix $e_c\otimes e_d\to e_{\theta(c,d)}$. At $h=1$ the main examples, all permuting the matrix units, are as follows:
$$\varphi(e_{ac})=e_{ca}\ ,\ e_{-a-c,a}\ ,\ e_{-c,a}\ ,\ e_{a-c,a}\ ,\ e_{a-c,a-2c}$$

The first map is the transposition, the second one rotates the triple $(a,c,-a-c)$, whose sum is $0$, the next ones have orders $4,6$, and the last one, coming from Arnold's cat map, has infinite order. We call $\theta$ nondegenerate when, for any $k$ such that $\theta^k\neq1$, the only vector of type $(x,0)$ fixed by $\theta^k$ is $0$. This holds for the transposition, and for any $\theta$ of order $s$ such that $\theta^k-1$ is invertible for $k\neq0(s)$. Here the order of $\theta$ is computed over $\mathbb Z$, the reduction of $\theta$ modulo $N$ having finite order, and $\varphi_\theta$ permutes the matrix units when the off-diagonal blocks of $\theta$ are invertible over $\mathbb Z_N$. Our main result is as follows:

\begin{thma}
For any $s\in\{1,2,\ldots,\infty\}$ there are nondegenerate matrices $\theta\in GL_{2h}(\mathbb Z)$ of order $s$, and for any such $\theta$, the block modification $\widetilde{W}=(id\otimes\varphi_\theta)W$ satisfies, with $d\to\infty$, then $N\to\infty$, with $mn=t$,
$$\frac{\widetilde{W}}{d}\to\pi^s_t$$
in $*$-moments. As examples, we can use the above maps for $s=2,3,4,6,\infty$, and for any $s\geq3$, the map $\varphi_\theta(e_{ac})=e_{Ta-c,a}$, with $T$ being the companion matrix of the minimal polynomial of $2\cos(2\pi/s)$.
\end{thma}

The proof is a counting argument over $\mathbb Z_N$, by removing interval blocks of noncrossing partitions, with the nondegeneracy assumption allowing the removal of the unbalanced blocks, and with the leading terms being exact at finite $N$. Observe that $s\in\{1,2,3,4,6,\infty\}$ is the crystallographic restriction for $GL_2(\mathbb Z)$, so that $h=1$ cannot cover more than this, and that the general maps $e_{ac}\to e_{Ta-c,a}$, with $T\in M_h(\mathbb Z)$, extend the $h=1$ examples for $s=3,4,6$, where $T=-1,0,1$.

\bigskip

More generally, given $\lambda\in\mathbb Z^{2h}$ and $q|N$, with $w=e^{2\pi i/q}$, we can consider the monomial transposition $\varphi_{\theta,\lambda}$, whose matrix is the monomial unitary $e_v\to w^{\lambda\cdot v}e_{\theta(v)}$. The pair $(\theta,\lambda)$ has an order $s\in\{1,2,\ldots,\infty\}$, computed over $\mathbb Z$, which is a multiple of the order of $\theta$, and our second result, which covers as well the cheap answer, and the twisted transposition $A\to A^tD$, is as follows:

\begin{thmb}
If $(\theta,\lambda)$ is nondegenerate, in a sense extending the above one, then for the block modification $\widetilde{W}=(id\otimes\varphi_{\theta,\lambda})W$ we have, in the same regime, with $q|N$,
$$\frac{\widetilde{W}}{d}\to\pi^s_t$$
in $*$-moments. In particular, with $D=diag(w^a)$, the map $\varphi(A)=A^tD$ produces $\pi^{2q}_t$, and the map $\varphi(A)=Tr(DA)1$ produces $\pi^q_t$.
\end{thmb}

Regarding the literature, the block modifications studied so far are mostly partial transposes, or more generally entry permutations of order $2$. On the Wishart side, we have \cite{aub}, \cite{aun}, \cite{bn1}, the exact formulas involving meanders from \cite{fsn}, the freeness results for partial transposes from \cite{mp1}, \cite{mp2}, extended to unitarily invariant matrices, in $*$-moments, in \cite{mp3}, the multipartite case, with a central limit theorem, in \cite{pyo}, a related block computation in \cite{yzh}, and the operator-valued approach from \cite{anv}, dealing with self-adjoint maps. General entry permutations were studied for Gaussian matrices in \cite{pop}, for Haar unitaries in \cite{mps}, and for Wigner matrices in \cite{aue}. Under suitable genericity conditions, the permuted matrices become there circular or semicircular, and free from the original matrix. Among the examples there, the closest to ours is the row-wise cyclic shift $(i,j)\to(i,j+i-1)$ from \cite{mps}, which becomes linear over $\mathbb Z_N$ with indices starting from $0$, of order $N$ on the finite index set. Also, maps of type $A\to Tr(BA)C$ and $A\to BA^tC$ were considered in \cite{bn2}, with $C$ scalar, and with $BC$ scalar, respectively.

\bigskip

Group structures on the block indices appear in \cite{ami} and \cite{azo}, where the transpose of an R-cyclic matrix, and the partial transpose of a unitarily invariant matrix, are decomposed by using the cyclic group $\mathbb Z_d$, and a finite group $G$, into free pieces, which form R-diagonal pairs. In the Wishart application of \cite{azo}, the self-adjoint summands $A_g+A_{g^{-1}}$, with $A_{g^{-1}}=A_g^*$, are free differences of dilated free Poisson laws, the group playing a different role from ours. Leg permutations in the tensor setting are discussed in \cite{npa}. As far as we can tell, linear maps of order $s\geq3$ of the index set, and the free Bessel laws $\pi^s_t$ with $s\geq3$, do not appear in this literature. Heuristically, the generic permutations correspond to a Gaussian regime, with circular limits, while our regime $m=t/n\to0$ is a Poisson regime, where the order $s$ of $\theta$ survives in the limit, via the measure $\varepsilon_s$.

\bigskip

{\em Story}. The problem solved in this paper answers a question raised at the end of \cite{ba3}, a problem on which our cat advisor for that book was quite optimistic, see Cat 16.15 there.
\begin{center}
\scalebox{0.18}{\pgfmathsetseed{271}\begin{tikzpicture}[grain/.style={postaction={draw=black!42,fill=none,line width=.31pt,dash pattern=on 2.4pt off .58pt on .8pt off .32pt,decorate,decoration={random steps,segment length=1.6pt,amplitude=.68pt}}},
outline/.style={draw=black!81,line width=1.08pt,grain},pencil/.style={draw=black!84,line width=.70pt,grain},sketch/.style={draw=black!61,line width=.46pt},
hair/.style={draw=black!61,line width=.31pt},faint/.style={draw=black!35,line width=.26pt},dark/.style={fill=black!84},mid/.style={fill=black!61},light/.style={fill=black!35},
x=1pt,y=1pt,xscale=.65,yscale=-.65,
                    line cap=round,line join=round]
\path[outline,fill=white] svg {
 M 207 608 C 185 600 164 591 134 593
 C 105 594 76 596 57 608 C 46 614 38 622 38 630
 C 38 638 47 644 56 647 C 69 652 92 652 107 650
 Q 111 649 115 648 L 111 646 Q 117 646 121 643
 L 117 641 Q 122 642 125 638 C 123 635 118 631 113 629
 C 136 628 168 637 196 636 C 209 633 214 623 207 608 Z};
\path[dark] svg {
 M 39 627 C 36 639 56 649 75 649 C 56 650 39 645 37 635 Z
 M 87 617 C 101 615 119 621 128 632
 C 116 626 105 622 94 620 L 102 624 Z};
\path[sketch] svg {
 M 45 618 Q 64 596 111 594 M 54 644 Q 69 651 91 649
 M 84 618 Q 103 617 121 632 M 94 621 Q 110 625 124 637
 M 100 624 Q 111 631 120 637 M 111 638 Q 118 643 123 642 M 102 640 Q 110 646 115 647
 M 133 631 Q 162 635 174 636};
\path[faint] svg {M 52 613 Q 70 602 91 600 M 50 640 Q 54 645 64 646};
\path[outline,fill=white] svg {
 M 281 154 C 280 137 277 119 272 103
 C 265 83 255 58 258 39 C 258 32 261 30 265 31
 C 284 35 314 52 335 67
 C 350 65 372 61 393 65
 C 407 50 428 31 448 24 Q 455 21 456 30
 C 459 51 456 83 453 106 L 455 115 452 113
 C 455 128 457 140 455 153 L 458 162 454 160
 Q 458 181 452 193 L 454 204 450 199
 Q 446 215 453 237 C 464 265 459 342 454 390
 C 452 409 449 428 451 444
 C 462 466 476 495 477 525 C 479 552 469 579 463 594
 C 463 618 468 638 478 657
 C 484 668 493 681 488 690 Q 485 697 473 697
 Q 467 700 458 698 C 444 699 435 695 428 683
 Q 423 675 415 666 C 404 665 399 669 390 677
 Q 378 687 365 683 Q 357 687 347 683
 Q 334 686 326 679 Q 321 675 321 670
 Q 313 673 304 673 C 302 684 300 692 293 696
 Q 285 701 277 698 Q 266 701 258 697
 Q 245 698 239 691 Q 236 686 237 679
 C 226 683 215 681 208 675 Q 204 670 204 659
 C 182 645 166 627 158 600 C 149 575 144 552 148 522
 C 151 496 161 463 175 449 Q 182 441 189 439
 C 188 409 195 382 207 354 C 222 319 241 292 257 271
 Q 263 242 272 214 Q 277 200 277 190 L 275 193
 Q 277 176 281 161 Z};
\path[outline] svg {
 M 257 271 C 254 310 239 355 235 409
 C 232 453 236 487 242 523 C 243 567 252 609 251 638
 C 252 650 242 656 239 666 Q 236 673 237 679
 M 307 668 C 305 647 309 609 311 573
 C 314 539 318 511 319 495
 M 378 473 C 376 493 380 520 388 547
 C 394 570 397 593 405 615 Q 414 642 415 666
 M 450 432 C 449 458 450 481 457 511
 C 464 547 460 570 463 596
 M 189 439 C 190 466 197 489 211 513 Q 223 531 227 544
 M 205 661 Q 208 645 221 640 Q 234 632 249 641
 M 320 673 Q 325 650 341 644 C 360 631 378 639 391 649
 Q 399 655 407 658};
\path[pencil] svg {
 M 223 643 C 214 653 211 667 216 677
 M 237 640 C 228 650 225 665 229 678
 M 250 656 Q 264 654 281 664
 M 264 661 C 256 671 253 685 258 696
 M 282 667 C 275 677 273 689 278 698
 M 346 644 Q 330 655 334 681
 M 360 643 C 349 655 344 672 348 683
 M 376 648 Q 361 664 365 682
 M 441 666 Q 450 664 455 667
 M 453 668 C 461 680 462 691 457 697
 M 466 663 C 476 675 479 690 473 696
 M 479 666 Q 489 684 483 693};
\path[dark] svg {
 M 250 285 C 227 317 204 355 195 389 C 201 354 225 313 250 285 Z
 M 191 448 C 193 474 203 494 214 515 Q 196 494 191 470 Z
 M 236 397 C 236 368 246 329 254 306 Q 241 351 236 397 Z
 M 243 537 Q 247 594 253 615 Q 253 592 243 537 Z
 M 315 527 Q 304 620 306 665 Q 301 642 309 560 Z
 M 380 494 Q 383 529 397 575 Q 391 537 380 494 Z
 M 450 442 Q 451 481 460 526 Q 459 483 450 442 Z
 M 406 615 Q 417 650 414 668 L 409 664 Q 414 650 406 615 Z
 M 237 674 Q 235 687 241 692 L 245 694 Q 238 687 240 676 Z
 M 264 662 Q 251 682 258 694 Q 255 683 266 663 Z
 M 279 672 Q 273 691 279 696 L 275 697 Q 271 688 279 672 Z
 M 345 643 Q 329 661 334 680 L 331 677 Q 327 658 345 643 Z
 M 454 670 Q 464 685 458 696 L 462 695 Q 466 685 454 670 Z};
\path[sketch] svg {
 M 261 271 C 243 339 232 374 233 420
 M 188 454 Q 191 473 197 485 M 152 513 Q 146 540 151 560
 M 150 562 Q 153 583 166 608 M 245 552 Q 248 586 249 601
 M 309 592 Q 304 638 304 649 M 396 567 Q 400 592 404 603
 M 459 261 Q 463 311 455 369 M 453 379 L 452 398
 M 468 490 Q 481 534 469 564 M 463 616 Q 463 636 474 651
 M 218 678 L 225 679 M 242 693 Q 249 697 254 696
 M 281 698 L 289 697 M 369 683 Q 380 683 387 677};
\path[mid] svg {
 M 346 305 Q 350 311 357 336 Q 351 330 346 305 Z
 M 363 292 Q 368 306 361 330 Q 363 310 363 292 Z
 M 356 327 Q 360 338 359 365 Q 356 356 356 327 Z
 M 310 431 Q 317 440 319 455 Q 313 450 310 431 Z
 M 388 420 Q 390 438 379 464 Q 382 445 388 420 Z};
\path[sketch] svg {
 M 346 302 Q 354 314 357 335 M 360 316 Q 366 321 365 299
 M 358 337 Q 362 353 356 374 M 355 386 Q 352 401 354 414
 M 313 439 L 317 455 M 385 418 Q 384 442 381 451
 M 391 424 L 387 439 M 448 455 Q 446 476 452 499};
\path[faint] svg {
 M 319 234 Q 311 238 307 246 M 328 236 L 324 244
 M 294 274 Q 285 288 282 299 M 276 305 L 273 317
 M 412 266 Q 419 279 418 288 M 416 280 L 420 288
 M 352 374 L 350 384 M 312 467 L 313 477
 M 386 529 L 390 545 M 391 546 L 395 559};
\begin{scope}
 \clip svg {M 316 477 Q 344 464 366 476
   Q 357 516 376 552 Q 390 563 398 586 L 414 649 411 664
   Q 399 661 390 650 Q 376 632 355 638 Q 333 639 322 664
   L 306 671 Q 305 605 316 518 Z};
 \foreach \i in {0,...,63}{
   \pgfmathsetmacro{\yy}{502+3.45*\i}
   \pgfmathsetmacro{\reach}{min(426,336+1.23*\i)+7*sin(17*\i)+2*cos(93*\i)}
   \pgfmathsetmacro{\rise}{(\reach-301)*(.87+.07*sin(10*\i))+1.2*sin(29*\i)}
   \pgfmathsetmacro{\shade}{37+min(43,.74*\i)+10*sin(71*\i)}
   \pgfmathsetmacro{\weight}{1.2+.49*(1+sin(93*\i))+.012*\i}
   \fill[black!\shade] (301,\yy)
     .. controls (314,{\yy-10}) and ({\reach-8},{\yy-\rise+4.3})
     .. (\reach,{\yy-\rise})
     .. controls ({\reach-10},{\yy-\rise+9}) and (314,{\yy-10+\weight})
     .. (301,{\yy+\weight}) -- cycle;
 }
 \foreach \i in {0,...,35}{
   \pgfmathsetmacro{\xx}{287+3.95*\i}
   \draw[black!61,line width=.66pt] (\xx,{682+2*sin(33*\i)})
     .. controls ({\xx+8},671) and ({\xx+18},660)
     .. ({\xx+24+2*sin(63*\i)},{650+7*cos(28*\i)});
 }
\end{scope}
\foreach \i in {0,...,9}{
 \pgfmathsetmacro{\xx}{198+3.5*\i}
 \pgfmathsetmacro{\yy}{491+3.3*\i+3*cos(61*\i)}
 \pgfmathsetmacro{\ll}{47-1.6*\i+6*sin(37*\i)}
 \pgfmathsetmacro{\shade}{39+19*cos(18*\i)}
 \draw[black!\shade,line width=.55pt] (\xx,\yy)
   .. controls ({\xx+7},{\yy+13}) and ({\xx+14},{\yy+\ll-11})
   .. ({\xx+16},{\yy+\ll});
}
\path[hair] svg {
 M 197 499 Q 206 523 211 545 M 205 498 Q 215 525 220 551
 M 218 525 Q 225 543 227 559 M 227 535 L 234 560
 M 463 485 Q 470 510 469 529 M 465 506 L 469 536
 M 466 529 L 467 545 M 154 550 Q 154 559 157 569};
\path[dark] svg {
 M 261 36 Q 258 28 269 32 C 289 39 315 53 337 67
 L 333 70 Q 318 58 305 52 L 308 55 Q 291 45 280 41 L 288 46
 Q 279 40 270 37 L 275 41 Z
 M 259 48 Q 260 75 274 107 Q 259 79 257 59 Z
 M 329 68 Q 347 62 366 64 Q 344 65 330 72 Z
 M 389 64 Q 406 46 424 35 Q 409 47 395 68 Z
 M 448 25 Q 437 36 421 66 Q 427 45 438 34 Z
 M 455 89 Q 456 100 452 111 L 456 121 454 119 L 451 115 Z};
\path[pencil] svg {
 M 270 39 Q 289 55 299 84
 M 333 69 C 325 80 316 90 312 103
 M 393 65 Q 405 73 416 88
 M 449 31 Q 437 47 420 80};
\path[mid] svg {
 M 271 40 C 283 44 297 64 301 80 L 302 91
 C 295 75 285 55 277 51 L 282 61 Z
 M 447 33 Q 433 53 420 82 Q 424 61 434 48 L 432 54 Z
 M 333 72 Q 321 88 315 97 Q 318 84 328 73 Z};
\path[sketch] svg {
 M 260 46 Q 261 65 265 76 M 278 45 Q 290 49 300 58
 M 282 52 L 294 66 M 286 62 L 299 80
 M 294 76 L 302 88 M 420 75 Q 431 55 438 47
 M 426 59 L 436 46 M 433 44 L 444 31
 M 445 28 Q 452 23 454 26 M 456 37 Q 459 64 455 81
 M 333 67 Q 358 59 379 63 M 280 131 L 283 146
 M 453 139 L 457 153 M 455 168 L 456 181};
\path[faint] svg {
 M 266 55 L 274 68 M 269 67 L 277 81 M 277 80 L 281 92
 M 282 85 L 286 99 M 290 83 L 293 94
 M 306 71 L 312 76 M 308 77 L 312 79
 M 429 70 L 431 79 M 434 62 L 435 69 M 442 50 L 443 61
 M 447 56 L 446 71 M 441 69 L 441 78};
\path[mid] svg {
 M 351 76 Q 347 86 349 97 Q 354 104 354 114
 C 350 106 343 104 344 94 Q 345 84 351 76 Z
 M 363 69 Q 358 79 360 92 L 365 103
 Q 364 107 362 110 Q 359 103 356 100 Q 351 86 363 69 Z
 M 370 77 Q 372 84 381 90 L 383 96 378 104 373 118
 L 369 126 Q 370 112 375 101 Q 381 94 373 89 Z
 M 355 110 Q 359 114 361 123 L 363 115 Q 365 121 367 129
 Q 359 127 355 110 Z};
\path[hair] svg {
 M 340 103 L 338 120 M 342 107 L 341 122
 M 353 78 Q 348 86 350 92 M 366 69 L 364 78
 M 379 85 L 385 91 M 378 110 L 375 122
 M 343 139 Q 348 145 350 157 M 345 148 L 349 160
 M 382 148 Q 378 154 378 165};
\path[light] svg {
 M 300 146 Q 307 133 322 135 Q 334 135 338 151
 Q 328 137 317 139 Q 309 139 300 146 Z
 M 382 142 Q 387 124 403 121 Q 415 119 422 124
 Q 406 121 398 126 Q 389 130 382 142 Z};
\path[outline,fill=black!4] svg {
 M 301 146 C 308 137 317 136 324 139
 C 332 141 337 150 339 158 Q 331 157 323 161
 C 312 164 304 155 301 146 Z
 M 382 151 C 383 138 390 127 402 125 Q 414 122 421 127
 C 419 139 414 149 404 153 Q 394 157 386 152 L 381 155 Z};
\path[mid] svg {
 M 306 144 Q 316 136 327 142 Q 332 147 332 152
 C 328 159 313 161 308 152 Q 306 148 306 144 Z
 M 388 138 Q 393 126 404 125 L 416 126
 C 418 138 411 148 401 149 Q 388 149 388 138 Z};
\path[dark] svg {
 M 301 145 Q 308 135 319 136 C 332 136 339 150 340 159
 L 337 157 C 333 149 327 141 319 141 Q 309 140 301 148 L 297 147 Z
 M 302 147 Q 306 156 313 160 Q 304 156 301 151 Z
 M 319 161 Q 329 157 339 157 L 340 160 Q 335 158 324 162 Z
 M 381 155 C 381 141 387 129 397 125 Q 410 120 423 126
 L 418 130 Q 402 123 392 133 Q 385 142 384 153 Z
 M 389 153 Q 407 157 416 141 Q 412 157 394 156 Z
 M 309 143 C 311 139 318 138 323 141 C 329 143 330 151 326 154
 C 320 158 311 154 309 149 Q 308 146 309 143 Z
 M 390 135 C 392 129 397 126 404 127 C 411 126 415 131 413 136
 C 411 143 404 147 397 145 Q 389 144 390 135 Z};
\path[fill=white] svg {
 M 315 143 Q 318 141 320 143 Q 321 147 317 147 Q 314 147 315 143 Z
 M 395 131 Q 397 128 400 130 Q 402 133 399 135 Q 395 136 395 131 Z};
\path[sketch] svg {
 M 300 143 Q 306 134 319 134 M 307 157 Q 313 166 321 164
 M 324 164 L 331 162 M 384 155 Q 391 160 402 158
 M 412 154 Q 419 147 422 136};
\path[faint] svg {
 M 294 142 L 299 137 M 298 138 Q 302 134 305 132
 M 321 132 L 328 134 M 392 122 L 401 119
 M 419 122 L 424 123 M 326 168 L 331 166 M 395 162 L 402 161};
\path[dark] svg {
 M 347 184 C 351 180 360 178 370 180 Q 377 180 375 185
 Q 374 190 368 195 L 363 202 Q 362 204 360 201
 Q 357 196 353 193 Q 347 190 347 184 Z};
\path[fill=black!23] svg {
 M 350 185 Q 357 181 366 182 Q 377 182 371 186
 Q 368 184 366 187 Q 363 190 362 197 Q 360 194 357 190
 Q 354 187 352 189 Q 351 187 350 185 Z};
\path[fill=white] svg {M 351 185 Q 359 181 366 183 Q 357 184 353 186 Z};
\path[dark] svg {
 M 361 199 Q 364 201 362 209 Q 367 214 374 214
 Q 367 215 362 212 Q 356 213 349 218 Q 342 223 335 221
 Q 342 221 348 215 Q 353 211 359 209 Z};
\path[pencil] svg {
 M 335 220 Q 339 224 347 219 M 372 214 Q 380 217 386 213};
\path[mid] svg {
 M 347 229 Q 355 232 364 231 Q 375 230 381 225
 Q 374 233 366 234 L 368 233 Q 360 236 353 233 L 356 233 Z};
\path[hair] svg {
 M 348 232 Q 360 240 370 235 M 355 238 L 363 239
 M 315 188 Q 313 191 312 196 M 317 185 L 316 191
 M 392 181 Q 400 183 403 188 M 398 181 L 405 187
 M 332 218 L 331 222 M 387 213 L 390 211};
\foreach \x/\y/\r in {322/199/.8,329/199/.95,335/201/.7,318/204/.8,
  325/205/.85,332/207/.65,320/210/.63,389/196/.82,396/194/.85,
  403/194/.65,393/201/.76,400/199/.9,404/204/.59}
  \fill[black!61] (\x,\y) ellipse[x radius=\r pt,y radius=.65pt];
\path[mid] svg {
 M 331 200 Q 303 191 279 198 Q 301 190 331 199 Z
 M 328 204 C 306 206 288 214 273 227 Q 297 205 328 203 Z
 M 330 207 Q 305 216 284 241 Q 303 215 330 206 Z
 M 334 208 Q 316 226 309 248 Q 315 224 333 207 Z
 M 391 195 Q 417 183 443 188 Q 419 183 391 196 Z
 M 395 198 Q 424 195 453 207 Q 429 195 395 199 Z
 M 395 201 C 416 206 436 215 446 227 Q 426 208 395 202 Z
 M 390 203 Q 413 216 424 235 Q 413 219 390 204 Z};
\path[faint] svg {
 M 325 201 Q 298 196 280 205 M 321 209 Q 297 222 290 235
 M 399 195 Q 423 191 437 194 M 402 206 Q 418 213 431 225
 M 280 190 Q 276 201 275 209 M 449 197 Q 446 203 446 209};
\path[hair] svg {
 M 277 151 Q 281 164 277 177 M 279 170 L 275 182
 M 450 175 Q 453 183 450 190 M 452 183 L 450 193
 M 307 177 L 304 182 M 309 180 L 305 187 M 312 180 L 309 186
 M 341 218 Q 335 225 334 230 M 337 222 L 334 228
 M 379 225 Q 385 220 387 216 M 385 223 L 390 216
 M 346 233 L 351 237 M 352 234 L 356 239 M 357 235 L 359 239
 M 367 235 L 364 239 M 372 233 L 369 236
 M 343 153 Q 345 160 345 165 M 380 156 L 377 166};
\path[faint] svg {
 M 282 178 L 279 185 M 284 180 L 282 187 M 287 181 L 285 185
 M 400 172 L 404 174 M 404 170 L 409 175
 M 402 182 L 409 186 M 406 182 L 414 186 M 408 180 L 414 183
 M 345 220 L 342 225 M 348 220 L 344 227
 M 355 240 L 358 243 M 361 240 L 363 242 M 366 239 L 364 242
 M 431 202 L 437 204 M 427 208 L 434 212 M 436 212 L 440 216};
\path[draw=black!35,line width=.34pt] svg {
 M 310 152 Q 313 155 316 155 M 314 155 L 316 157
 M 322 156 L 324 155 M 325 155 L 327 152
 M 391 141 L 394 144 M 394 143 L 395 146
 M 399 145 L 399 147 M 404 145 L 406 143 M 409 142 L 411 138};
\begin{scope}[shift={(-430,590)},
 pencil/.style={draw=black!84,line width=.70pt},
 outline/.style={draw=black!84,line width=.89pt}]
 \path[mid] svg {
   M 124 48 C 144 54 157 47 172 37 C 187 26 205 21 217 26
   Q 226 29 229 35 Q 223 27 214 26 C 199 23 186 30 173 40
   C 155 52 141 55 124 52 Z};
 \path[hair] svg {M 133 51 Q 152 54 172 39};
 \path[sketch,fill=white] svg {
   M 66 58 Q 58 66 53 73 L 44 78 Q 43 79 46 80
   L 54 77 Q 58 76 60 72 L 76 62 Z
   M 113 51 Q 122 58 126 62 Q 136 62 144 59
   Q 149 57 155 58 Q 158 59 154 60 L 149 61
   Q 152 60 155 61 L 148 63 Q 138 67 125 68
   Q 119 66 109 60 Z};
 \path[pencil,fill=white] svg {
   M 14 56 Q 23 51 31 43 Q 37 37 47 35
   Q 45 30 47 25 Q 51 18 57 21 Q 61 24 61 31
   C 75 28 85 21 98 20 C 111 18 123 22 129 32
   Q 135 40 133 48 Q 132 55 126 60
   Q 121 63 114 64 C 103 64 94 60 87 61
   Q 78 64 70 66 L 64 66 Q 57 70 47 66
   Q 38 63 28 62 Q 18 63 14 58 Z};
 \path[pencil,fill=white] svg {
   M 70 58 Q 66 63 62 66 Q 55 68 49 73 L 40 81
   Q 36 83 30 83 Q 26 82 24 84 Q 25 86 31 85
   L 25 87 Q 25 89 32 87 L 29 89 Q 34 89 40 86
   Q 44 85 48 81 L 57 75 Q 69 70 77 63};
 \path[pencil,fill=white] svg {
   M 111 44 C 103 45 99 53 101 59 Q 103 66 114 68
   Q 124 70 130 74 L 142 81 Q 146 84 152 83
   L 158 82 Q 159 81 154 81 L 160 80 Q 161 78 155 79
   L 158 77 Q 156 76 151 78 L 145 79 L 135 71
   Q 130 67 123 63 Q 128 60 130 56};
 \path[outline,fill=white,line width=.70pt] svg {
   M 54 44 C 48 41 46 32 47 24 C 48 17 53 12 59 13
   C 65 14 69 20 68 27 Q 67 36 59 40};
 \path[mid] svg {
   M 51 31 C 48 24 52 16 58 16 Q 65 17 65 24
   C 63 19 59 18 56 21 Q 51 23 53 31 L 55 37 Z};
 \path[sketch] svg {M 53 28 Q 52 20 59 19 M 55 36 Q 57 32 62 30
   M 58 34 Q 62 33 64 28 M 50 42 L 54 44};
 \path[pencil,fill=white] svg {
   M 46 34 Q 40 31 39 26 Q 38 22 41 20 Q 44 18 48 21
   L 49 22 Q 46 25 47 30};
 \path[hair] svg {M 41 23 Q 44 21 46 24 M 41 26 Q 42 29 44 29};
 \path[dark] svg {
   M 32 46 Q 33 42 37 41 Q 41 41 42 45
   Q 40 49 35 49 Q 32 49 32 46 Z
   M 13 55 Q 16 54 18 56 Q 18 59 15 60 Q 12 59 12 57 Z
   M 15 60 Q 20 62 23 61 Q 20 64 16 62 Z};
 \fill[white] (35.4,43.8) circle[radius=.97pt];
 \path[sketch] svg {M 32 42 Q 36 38 40 40 M 36 51 Q 40 51 42 48
   M 21 61 Q 24 62 27 60 M 81 27 Q 94 19 103 21
   M 118 24 Q 126 28 129 36 M 131 39 Q 134 50 127 56
   M 102 58 Q 106 64 112 65 M 143 81 L 150 82};
 \path[mid] svg {
   M 23 55 Q 14 47 3 48 Q 14 46 23 54 Z
   M 25 56 Q 7 51 0 54 Q 10 50 25 55 Z
   M 25 58 Q 10 58 1 63 Q 10 57 25 57 Z
   M 28 59 Q 14 64 9 70 Q 15 63 28 58 Z};
 \foreach \x/\y in {23/54,26/54,24/57,28/56}
   \fill[black!61] (\x,\y) circle[radius=.48pt];
 \path[hair] svg {
   M 48 61 L 51 65 M 51 61 L 55 66 M 54 61 L 57 65
   M 76 59 L 79 62 M 80 58 L 82 61 M 84 57 L 86 60
   M 87 57 L 90 60 M 92 57 L 95 60
   M 115 56 Q 119 58 125 56 M 115 59 Q 121 60 125 57
   M 118 61 L 124 59 M 119 65 L 124 67
   M 57 73 L 64 69 M 133 71 L 139 76};
 \path[faint] svg {
   M 66 37 L 70 33 M 71 36 L 77 32 M 80 31 L 86 28
   M 91 26 Q 100 23 106 24 M 109 24 L 114 26
   M 116 31 L 121 34 M 121 33 L 125 37
   M 96 53 L 99 55 M 110 46 L 114 45
   M 29 52 L 31 52 M 44 54 L 47 55};
\end{scope}
\end{tikzpicture}}
\end{center}

Interestingly, as we will see in this paper, this problem is basically solved by Arnold's cat map. Moral of the story, cats seem far smarter than both of us humans and AI.

\bigskip

The paper is organized as follows: in sections 1-2 we discuss the block-modified Wishart matrices, their asymptotic $*$-moments, the free Bessel laws, and the free Bessel problem, in sections 3-4 we introduce the linear transpositions, and we prove Theorem A, in section 5 we discuss examples, and in section 6 we discuss the monomial transpositions, and prove Theorem B.

\section{Block-modified Wishart matrices}

Let $d,n\in\mathbb N$, and $m>0$ with $M=dm\in\mathbb N$, and let $Y$ be a $dn\times M$ matrix with independent standard complex Gaussian entries, normalized by $E(|Y_{xa,k}|^2)=1$. Here the rows are indexed by pairs $xa$, with $x\in\{1,\ldots,d\}$ and $a\in\{1,\ldots,n\}$. We consider the complex Wishart matrix $W=YY^*$, and we write it as follows, with $W_{(ac)}\in M_d(\mathbb C)$ being its $d\times d$ blocks, and $e_{ac}\in M_n(\mathbb C)$ being the matrix units:
$$W=\sum_{ac}W_{(ac)}\otimes e_{ac}\in M_d(\mathbb C)\otimes M_n(\mathbb C)$$

Given a linear map $\varphi:M_n(\mathbb C)\to M_n(\mathbb C)$, the block-modified matrix is then $\widetilde{W}=(id\otimes\varphi)W=\sum_{ac}W_{(ac)}\otimes\varphi(e_{ac})$. Equivalently, in terms of the entries, we have the following formula, with $\Lambda\in M_n(\mathbb C)\otimes M_n(\mathbb C)$ being the matrix associated to $\varphi$, as in \cite{bn2}:
$$\widetilde{W}_{xb,yd}=\sum_{ac}\Lambda_{ab,cd}W_{xa,yc}\quad,\quad\Lambda_{ab,cd}=\varphi(e_{ac})_{bd}$$

Pictorially, when $\varphi$ maps matrix units to scalar multiples of matrix units, as will be the case in this paper, $\widetilde{W}$ is obtained from $W$ by moving its $d\times d$ blocks around, with phases. For instance, for the transposition, regarding $W$ as an $n\times n$ matrix of $d\times d$ blocks, we have:
$$W=\begin{pmatrix}W_{(11)}&W_{(12)}&W_{(13)}\\ W_{(21)}&W_{(22)}&W_{(23)}\\ W_{(31)}&W_{(32)}&W_{(33)}\end{pmatrix}\quad\implies\quad\widetilde{W}=\begin{pmatrix}W_{(11)}&W_{(21)}&W_{(31)}\\ W_{(12)}&W_{(22)}&W_{(32)}\\ W_{(13)}&W_{(23)}&W_{(33)}\end{pmatrix}$$

We use colored exponents $e_r\in\{1,*\}$, and we set $\Lambda^1=\Lambda$, and $\Lambda^*_{ab,cd}=\overline{\Lambda}_{cd,ab}$. Since $W$ is self-adjoint, the adjoint $\widetilde{W}^*$ is given by the same formula, with $\Lambda$ replaced by $\Lambda^*$. Also, we denote by $tr$ the normalized trace, by $|\sigma|$ the number of cycles of a permutation $\sigma\in S_p$, and by $\gamma\in S_p$ the full cycle $r\to r+1$. With these conventions, we have the following formula, which is the colored version, from Proposition 1.4 in \cite{ba2}, of the formula in \cite{bn2}, written in our notation:

\begin{proposition}
\label{prop:moments}
The $*$-moments of the block-modified Wishart matrix $\widetilde{W}/d$ are given by
$$E\,tr\left(\frac{\widetilde{W}^{e_1}}{d}\ldots\frac{\widetilde{W}^{e_p}}{d}\right)=\sum_{\sigma\in S_p}d^{|\sigma|+|\sigma^{-1}\gamma|-p-1}(mn)^{|\sigma|}\Phi_n(\sigma,e)$$
where $\Phi_n(\sigma,e)=n^{-|\sigma|-1}\sum_{ij}\prod_r\Lambda^{e_r}_{i_rj_r,i_{\sigma(r)}j_{r+1}}$, with $i,j\in\{1,\ldots,n\}^p$, and indices of $j$ taken modulo $p$.
\end{proposition}

\begin{proof}
With $x,b$ ranging over $\{1,\ldots,d\}^p$ and $\{1,\ldots,n\}^p$, and indices modulo $p$, we have:
$$tr(\widetilde{W}^{e_1}\ldots\widetilde{W}^{e_p})=\frac{1}{dn}\sum_{xbac}\prod_r\Lambda^{e_r}_{a_rb_r,c_rb_{r+1}}W_{x_ra_r,x_{r+1}c_r}$$

Now since $W_{xa,yc}=\sum_kY_{xa,k}\overline{Y}_{yc,k}$, the Wick formula gives:
$$E\left(\prod_rW_{x_ra_r,x_{r+1}c_r}\right)=\sum_{\tau\in S_p}\sum_k\prod_r\delta_{x_r,x_{\tau(r)+1}}\delta_{a_r,c_{\tau(r)}}\delta_{k_r,k_{\tau(r)}}$$

The sum over $k$ gives $M^{|\tau|}$, and the sum over $x$ gives $d^{|\gamma\tau|}$. With $\sigma=\tau^{-1}$ we have $c_r=a_{\sigma(r)}$, as well as $|\tau|=|\sigma|$ and $|\gamma\tau|=|\sigma^{-1}\gamma|$, so we obtain:
$$E\,tr(\widetilde{W}^{e_1}\ldots\widetilde{W}^{e_p})=\frac{1}{dn}\sum_{\sigma\in S_p}d^{|\sigma^{-1}\gamma|}(dm)^{|\sigma|}n^{|\sigma|+1}\Phi_n(\sigma,e)$$

But this gives the formula in the statement, and we are done.
\end{proof}

We embed as usual $NC(p)\subset S_p$, by cycling each block increasingly. It is well-known that $|\sigma|+|\sigma^{-1}\gamma|\leq p+1$, with equality precisely when $\sigma\in NC(p)$, see \cite{bia}. Thus, we obtain:

\begin{theorem}
\label{thm:dlimit}
With $d\to\infty$, the $*$-moments of $\widetilde{W}/d$ converge to the sums over $\sigma\in NC(p)$ of the quantities $(mn)^{|\sigma|}\Phi_n(\sigma,e)$, with $\Phi_n(\sigma,e)$ being the numbers constructed in Proposition \ref{prop:moments}.
\end{theorem}

\begin{proof}
This follows from Proposition \ref{prop:moments}, because the exponent of $d$ there is $\leq0$, with equality precisely for the noncrossing partitions.
\end{proof}

Here and below, the convergence is that of the expected normalized $*$-moments, computed in Proposition \ref{prop:moments}. Also, the conditions $M=dm\in\mathbb N$ and $mn=t$ force $t$ to be rational, but we can take instead $M=M(d)$ with $M/d\to m$, the factor $(mn)^{|\sigma|}$ in Proposition \ref{prop:moments} becoming $(nM/d)^{|\sigma|}$, and the limiting formulae hold then for any real $m,t>0$.

\bigskip

As a basic illustration, for $\varphi=id$ we have $\Lambda_{ab,cd}=\delta_{ab}\delta_{cd}$, so the indices in the definition of $\Phi_n$ are subject to $i_r=j_r$ and $i_{\sigma(r)}=i_{r+1}$, which means that $i$ is constant on the cycles of $\gamma\sigma^{-1}$, which has the same number of cycles as $\sigma^{-1}\gamma$. Thus, for $\sigma\in NC(p)$ we obtain $\Phi_n(\sigma,e)=n^{|\sigma^{-1}\gamma|-|\sigma|-1}=n^{p-2|\sigma|}$, and we recover the Marchenko-Pastur theorem \cite{mpa}, as follows:

\begin{theorem}
For $\varphi=id$ we have, with $d\to\infty$, the convergence in moments
$$\frac{W}{dn}\to\pi_{m/n}$$
with $\pi_t$ being the free Poisson law of parameter $t$.
\end{theorem}

\begin{proof}
By Theorem \ref{thm:dlimit} and the above computation, the moments of $W/dn$ converge to $n^{-p}\sum_{\sigma\in NC(p)}(mn)^{|\sigma|}n^{p-2|\sigma|}=\sum_{\sigma\in NC(p)}(m/n)^{|\sigma|}$, which are the moments of $\pi_{m/n}$.
\end{proof}

\section{Free Bessel laws and problem}

The free Bessel law $\pi^s_t$, with $s\in\{1,2,\ldots,\infty\}$ and $t>0$, is the compound free Poisson law $\pi_{t\varepsilon_s}$, with $\varepsilon_s$ being the uniform measure on the $s$-th roots of unity \cite{bb+}. In terms of free cumulants, as in \cite{nsp}, \cite{vdn}, the definition is as follows:

\begin{definition}
The free Bessel law $\pi^s_t$ is the $*$-distribution having as free cumulants
$$\kappa_e=t\,\delta(|e|=0(s))$$
where $|e|=\#\{r|e_r=1\}-\#\{r|e_r=*\}$ is the charge of $e$, with $0(\infty)$ meaning $0$.
\end{definition}

By the moment-cumulant formula, the $*$-moments are $M_e=\sum_{\sigma\in NC(p)}t^{|\sigma|}\prod_{b\in\sigma}\delta(|e_b|=0(s))$, with $e_b$ being the restriction of $e$ to the block $b$, and we call a block balanced when $|e_b|=0(s)$. At $s=1$ we have the free Poisson law $\pi_t$, and at $s=2$ we have the real free Bessel law $\pi^2_t$. In \cite{bb+} the laws $\pi^s_t$ appear as modified free Bessel laws, the notation $\pi^s_t$ there standing for a related real family, and we use here the conventions from \cite{ba3}. At $s=1$ all the $*$-moments of length $p$ equal $\sum_{\sigma\in NC(p)}t^{|\sigma|}$, and for $s\geq2$, here are the first $*$-moments of $\pi^s_t$, with the notation $M_e=tr(a^{e_1}\ldots a^{e_p})$, as computed by the program besselmoments.py:
$$\begin{array}{|c|c|c|c|c|c|c|c|}
\hline
s&tr(a)&tr(aa^*)&tr(a^2)&tr(a^3)&tr(a^4)&tr(aa^*aa^*)&tr(a^2a^{*2})\\
\hline
2&0&t&t&0&t+2t^2&t+2t^2&t+2t^2\\
\hline
3&0&t&0&t&0&t+2t^2&t+t^2\\
\hline
4&0&t&0&0&t&t+2t^2&t+t^2\\
\hline
\infty&0&t&0&0&0&t+2t^2&t+t^2\\
\hline
\end{array}$$

In general, a block of length $l<s$ is balanced precisely when its charge is $0$, so the moments of length $p<s$ of $\pi^s_t$ coincide with those of $\pi^\infty_t$, and the order $s$ only becomes visible at length $p=s$, via the moment $tr(a^s)=t$, coming from the one-block partition.

\bigskip

At $s=\infty$, the $*$-distribution of $a\sim\Pi_t=\pi^\infty_t$ is invariant under the rotations $a\to\lambda a$ with $|\lambda|=1$, but this is not an R-diagonal element, because the free cumulant $\kappa_{11**}=t$ is nonzero. With $t\to\infty$, the law of $a/\sqrt t$ converges to the circular law, because only the alternating free cumulants of length $2$ survive. As an operator model, at $t=1$ we can take $a=c^*uc$, with $c$ circular and $u$ a Haar unitary, free from $c$, and in general we can take a sum of $l=\lceil t\rceil$ free copies of $c^*bc$, with $b$ normal, free from $c$, of law $(1-t/l)\delta_0+(t/l)\varepsilon_\infty$, with $\varepsilon_\infty$ being the Haar measure on the unit circle, because the free cumulants of $c^*bc$ are the moments of $b$, see \cite{nsp}.

\bigskip

As a matrix model, which is not a block-modified one, we can take $X=d^{-1}GJG^*$, with $G$ a $d\times L$ complex Gaussian matrix, with $L/d\to t$, and with $J$ the permutation matrix of an $L$-cycle. Indeed, this is a compound Wishart matrix, in the sense of \cite{mis}, whose limiting free cumulants are $\lim_dd^{-1}Tr(J^{|e|})=t\,\delta(|e|=0)$. This is the one-step time-lagged covariance matrix from statistics, whose limiting eigenvalue distribution was computed in \cite{bha}, \cite{jar}, \cite{ntw}, and which is the Brown measure of $\Pi_t$, by using the results in \cite{bha}. This measure is radial, with mass $(1-t)_+$ at $0$, and its radial distribution function $F(r)$, on the continuous part, is given by:
$$r^2=\frac{F}{t+F}(t-1+2F)^2$$

Thus the support is the annulus $(1-t)_+^{3/2}\leq|z|\leq\sqrt{1+t}$, and at $t=1$ we have $r^2=4F^3/(1+F)$. Here are the functions $F(r)$ for $t=1/2,1,2$, with $t=1$ in magenta:
$$\begin{tikzpicture}[xscale=3,yscale=2.4]
\draw[->] (0,0) -- (1.9,0) node[right] {$r$};
\draw[->] (0,0) -- (0,1.15) node[above] {$F$};
\draw[black!35] (0,1) -- (1.85,1);
\node[left] at (0,1) {$1$}; \node[below] at (1,0) {$1$}; \draw (1,0) -- (1,-0.03);
\draw[dashed] (0,0.5) -- ({sqrt(0.5/1)*0.5},0.5);
\draw[dashed] plot[domain=0.5:1,variable=\f,samples=40] ({sqrt(\f/(0.5+\f))*(2*\f-0.5)},\f);
\draw[thick,magenta] plot[domain=0:1,variable=\f,samples=60] ({sqrt(\f/(1+\f))*(2*\f)},\f);
\draw plot[domain=0:1,variable=\f,samples=60] ({sqrt(\f/(2+\f))*(1+2*\f)},\f);
\end{tikzpicture}$$

Whether the eigenvalue distributions of the block-modified matrices constructed in this paper converge as well to this measure is a separate question, that we will not discuss here.

\bigskip

The free Bessel problem asks for block modifications producing the laws $\pi^s_t$, in $*$-moments. Taken literally, the problem has an easy answer. Let $D\in M_n(\mathbb C)$ be diagonal, with the $s$-th roots of unity on the diagonal, each appearing $n/s$ times, and consider the map $\varphi(A)=Tr(DA)1$. We have then the following result:

\begin{proposition}
For $\varphi(A)=Tr(DA)1$, with $s|n$, we have $\widetilde{W}/d\to\pi^s_{mn}$ in $*$-moments, with $d\to\infty$, at any fixed $n$.
\end{proposition}

\begin{proof}
We have $\widetilde{W}=X\otimes1$ with $X=\sum_aD_aW_{(aa)}$, where $W_{(aa)}=Y_aY_a^*$, with $Y_a$ being the $d\times M$ submatrix of $Y$ formed by the rows $xa$. The matrices $W_{(aa)}/d$ are independent, and become with $d\to\infty$ free \cite{vo3}, \cite{vdn}, with free Poisson laws $\pi_m$ \cite{mpa}, whose free cumulants are all equal to $m$. Thus the free cumulants of $X/d$ become $\kappa_e=m\sum_aD_a^{|e|}=mn\,\delta(|e|=0(s))$, as desired.
\end{proof}

However, this is the standard model for compound free Poisson laws, in disguise, with $\varphi$ having rank $1$, and of type $Tr(BA)C$ with $C$ scalar, covered by Theorem 4.3 (1) in \cite{bn2}, so in order to have a meaningful problem, we must ask $\varphi$ to mix the blocks, in the way the transposition does. As a first attempt in this direction, one can try the twisted transposition $\varphi(A)=A^tD$, which is of type $BA^tC$, but with $BC=D$ not scalar, as required in Theorem 4.3 (3) in \cite{bn2}, and we will see in section 6 that this produces $\pi^{2s}_t$, in the regime $n\to\infty$, $mn=t$. In order to deal with all values of $s$, we will use instead the linear transpositions, from section 3. In fact, we will see in section 6 that the cheap answer, the twisted transposition and the linear transpositions are all particular cases of a single construction.

\bigskip

In order to formulate our criterion, we use the following convention: given numbers $\Phi_n(\sigma,e)$ as in Proposition \ref{prop:moments}, we say that they are asymptotically free Bessel of order $s$ if, for any $p\in\mathbb N$, any $\sigma\in NC(p)$ and any $e\in\{1,*\}^p$, we have:
$$\lim_{n\to\infty}\Phi_n(\sigma,e)=\prod_{b\in\sigma}\delta(|e_b|=0(s))$$

With this convention, the result that we will use is as follows:

\begin{theorem}
\label{thm:criterion}
If the numbers $\Phi_n(\sigma,e)$ are asymptotically free Bessel of order $s$, then with $d\to\infty$, followed by $n\to\infty$ with $mn=t$, we have $\widetilde{W}/d\to\pi^s_t$, in $*$-moments.
\end{theorem}

\begin{proof}
By Theorem \ref{thm:dlimit}, with $d\to\infty$ the $*$-moments of $\widetilde{W}/d$ become:
$$\sum_{\sigma\in NC(p)}(mn)^{|\sigma|}\Phi_n(\sigma,e)$$

Now with $n\to\infty$ and $mn=t$ we obtain the above $*$-moments of $\pi^s_t$, as desired.
\end{proof}

\section{Linear transpositions of indices}

Let $N\geq2$, $h\geq1$, and $n=N^h$, with $\{1,\ldots,n\}$ identified with $\mathbb Z_N^h$. Given a matrix $\theta\in GL_{2h}(\mathbb Z)$, we let it act on $\mathbb Z_N^h\times\mathbb Z_N^h$, and we use the following construction:

\begin{definition}
The linear transposition associated to $\theta$ is the map $\varphi_\theta:M_n(\mathbb C)\to M_n(\mathbb C)$ whose matrix $\Lambda_\theta$ is the permutation matrix $e_c\otimes e_d\to e_{\theta(c,d)}$. That is, $\varphi_\theta(e_{ac})=\sum_{bd}e_{bd}$, with the sum over $(b,d)$ such that $\theta(c,d)=(a,b)$.
\end{definition}

To be more precise, let us write $\theta=\begin{pmatrix}P&Q\\ R&T\end{pmatrix}$, with $P,Q,R,T\in M_h(\mathbb Z)$. The equation $\theta(c,d)=(a,b)$ reads $Pc+Qd=a$ and $Rc+Td=b$, so when $Q$ is invertible over $\mathbb Z_N$, the map $\varphi_\theta$ sends matrix units to matrix units, according to the following formula:
$$\varphi_\theta(e_{ac})=e_{Rc+TQ^{-1}(a-Pc),Q^{-1}(a-Pc)}$$

When $R$ is invertible too, $\varphi_\theta$ permutes the matrix units, and $\widetilde{W}$ is obtained from $W$ by moving the $d\times d$ block at position $(a,c)$ to a position depending linearly on $(a,c)$. Observe also that we have $\Lambda_\theta^*=\Lambda_{\theta^{-1}}$, so that the adjoint $\widetilde{W}^*$ is the block modification of $W$ by $\varphi_{\theta^{-1}}$. At $h=1$, the main examples are as follows:
$$\begin{array}{|c|c|c|c|}
\hline
s&\theta&\theta(c,d)&\varphi_\theta(e_{ac})\\
\hline
2&\begin{pmatrix}0&1\\1&0\end{pmatrix}&(d,c)&e_{ca}\\
\hline
3&\begin{pmatrix}0&1\\-1&-1\end{pmatrix}&(d,-c-d)&e_{-a-c,a}\\
\hline
4&\begin{pmatrix}0&1\\-1&0\end{pmatrix}&(d,-c)&e_{-c,a}\\
\hline
6&\begin{pmatrix}0&1\\-1&1\end{pmatrix}&(d,d-c)&e_{a-c,a}\\
\hline
\infty&\begin{pmatrix}2&1\\1&1\end{pmatrix}&(2c+d,c+d)&e_{a-c,a-2c}\\
\hline
\end{array}$$

The first map is the transposition, the second one rotates the triple $(a,c,-a-c)$, whose sum is $0$, and the third one is a rotation by $90^\circ$ of the index plane, so that the orbits of these maps on the matrix units are as follows:
$$\begin{tikzpicture}[scale=1.1]
\node (A) at (0,0) {$e_{ac}$};
\node (B) at (3,0) {$e_{-a-c,a}$};
\node (C) at (1.5,1.6) {$e_{c,-a-c}$};
\draw[->,magenta] (A) -- node[below] {$\varphi$} (B);
\draw[->,magenta] (B) -- node[right] {$\ \varphi$} (C);
\draw[->,magenta] (C) -- node[left] {$\varphi\ $} (A);
\node (D) at (6,0) {$e_{ac}$};
\node (E) at (9,0) {$e_{-c,a}$};
\node (F) at (9,1.6) {$e_{-a,-c}$};
\node (G) at (6,1.6) {$e_{c,-a}$};
\draw[->,magenta] (D) -- node[below] {$\varphi$} (E);
\draw[->,magenta] (E) -- node[right] {$\varphi$} (F);
\draw[->,magenta] (F) -- node[above] {$\varphi$} (G);
\draw[->,magenta] (G) -- node[left] {$\varphi$} (D);
\end{tikzpicture}$$

The last matrix in the table is Arnold's cat map, see \cite{aav}, and $s=1$ corresponds to $\theta=1$, and to $\varphi(A)=Tr(A)1$. Observe that the maps $\varphi_\theta$ act as linear maps of the discrete torus $\mathbb Z_N^h\times\mathbb Z_N^h$, as in the finite phase space formalism of quantum information, with the cat map appearing for $s=\infty$, and it would be interesting to understand the physical meaning of this. Back to work now, the numbers $\Phi_n$ from section 1 become here counting numbers, as follows:

\begin{proposition}
\label{prop:count}
For $\varphi=\varphi_\theta$ we have, with $v_r=(i_r,j_r)\in\mathbb Z_N^h\times\mathbb Z_N^h$, and $\theta_r=\theta^{\pm1}$ according to $e_r=1,*$,
$$\Phi_n(\sigma,e)=N^{-h(|\sigma|+1)}\#V(\sigma,e)$$
where $V(\sigma,e)=\{(v_1,\ldots,v_p)|v_r=\theta_r(i_{\sigma(r)},j_{r+1}),\forall r\}$, with the indices of $j$ taken modulo $p$.
\end{proposition}

\begin{proof}
We have $(\Lambda_\theta)_{ab,cd}=\delta((a,b)=\theta(c,d))$, and $(\Lambda_\theta^*)_{ab,cd}=\delta((c,d)=\theta(a,b))=\delta((a,b)=\theta^{-1}(c,d))$. Thus the product in the definition of $\Phi_n$ is $1$ precisely when $(i_r,j_r)=\theta_r(i_{\sigma(r)},j_{r+1})$ for any $r$, and $0$ otherwise.
\end{proof}

In what follows, $s\in\{1,2,\ldots,\infty\}$ is the order of $\theta$, computed over $\mathbb Z$, so that $\theta^k=1$ precisely when $k=0(s)$, and a block $b$ is balanced precisely when $\theta^{|e_b|}=1$. We will need the following notion:

\begin{definition}
We call $\theta\in GL_{2h}(\mathbb Z)$ nondegenerate when, for any $k\in\mathbb Z$ with $\theta^k\neq1$, the equation $\theta^k(x,0)=(x,0)$ with $x\in\mathbb Q^h$ has only the solution $x=0$.
\end{definition}

This holds when $\theta^k-1$ is invertible for any $k\neq0(s)$, and for the transposition too, because $\theta(x,0)=(0,x)$. Given $p\in\mathbb N$, we call $N$ admissible when, for any $|k|\leq p$ with $\theta^k\neq1$, the equation $\theta^k(x,0)=(x,0)$ with $x\in\mathbb Z_N^h$ has only the solution $x=0$. For $\theta$ nondegenerate, all large primes are admissible. As a first application, we can deal with the one-block partition $\gamma\in NC(p)$:

\begin{theorem}
\label{thm:oneblock}
For $\theta$ nondegenerate and $N$ admissible, we have $\Phi_n(\gamma,e)=1$ if $|e|=0(s)$, and $\Phi_n(\gamma,e)\leq N^{-h}$ otherwise.
\end{theorem}

\begin{proof}
For $\sigma=\gamma$ the equations read $v_r=\theta_rv_{r+1}$, so the solutions are determined by $v_1$, subject to $v_1=\theta^{|e|}v_1$. If $|e|=0(s)$ we obtain $N^{2h}$ solutions, and so $\Phi_n=1$. Otherwise, the kernel of $\theta^{|e|}-1$ intersects $\mathbb Z_N^h\times0$ trivially, so its projection on the second factor is injective, and we obtain at most $N^h$ solutions.
\end{proof}

\section{Counting solutions modulo N}

In this section we prove Theorem A. We use the counting formula from Proposition \ref{prop:count}, and more generally, given $A_1,\ldots,A_p\in M_{2h}(\mathbb Z_N)$, $\sigma\in S_p$ and a position $k$, we consider the following sets, with the second one being the cut version of the first one, at position $k$:
$$V(\sigma,A)=\left\{(v_1,\ldots,v_p)\Big|v_r=A_r(i_{\sigma(r)},j_{r+1}),\forall r\right\}$$
$$V_k(\sigma,A)=\left\{(v_1,\ldots,v_p,y)\Big|v_{k-1}=A_{k-1}(i_{\sigma(k-1)},y),\ v_r=A_r(i_{\sigma(r)},j_{r+1}),\forall r\neq k-1\right\}$$

Here $v_r\in\mathbb Z_N^h\times\mathbb Z_N^h$ and $y\in\mathbb Z_N^h$, and we have $V(\sigma,e)=V(\sigma,A)$, with $A_r=\theta_r$. The variables $j$ form a chain, with the equation at $r$ using $j_{r+1}$, and in the cut version this chain is opened at $k$, as follows, with a new variable $y$ replacing $j_k$ in the equation at $k-1$:
$$\begin{tikzpicture}[scale=1.1]
\foreach \x/\l in {0/k-2,1.6/k-1,3.2/k,4.8/k+1,6.4/k+2} {\fill (\x,0) circle (1.6pt); \node[below] at (\x,-0.1) {$\l$};}
\foreach \x in {1.6,4.8,6.4} \draw[->,shorten >=3pt,shorten <=3pt] (\x,0) to[bend right=35] node[above] {$j$} (\x-1.6,0);
\draw[->,magenta,thick,shorten >=3pt] (2.4,0.9) node[above] {$y$} to[bend right=20] (1.6,0);
\draw[magenta,thick] (2.25,0.15) -- (2.55,-0.15);
\node at (-0.8,0) {$\ldots$}; \node at (7.2,0) {$\ldots$};
\end{tikzpicture}$$

Since $V(\sigma,A)$ embeds into $V_k(\sigma,A)$, via $y=j_k$, the following crude bound, valid for arbitrary matrices $A_r$, possibly singular, applies to both sets:

\begin{lemma}
\label{lem:crude}
For any $\sigma\in NC(p)$, any position $k$ and any $A_1,\ldots,A_p\in M_{2h}(\mathbb Z_N)$ we have $\#V_k(\sigma,A)\leq N^{h(|\sigma|+1)}$.
\end{lemma}

\begin{proof}
By rotating the indices, which preserves the noncrossing partitions cycled increasingly, we can assume $k=1$. We show that any element of $V_1(\sigma,A)$ is determined by $y$, and by the values $i_a$, with $a$ ranging over the minima of the blocks of $\sigma$. Indeed, let us go through $r=p,p-1,\ldots,1$. At step $r$, the input $j_{r+1}$ is either $y$, for $r=p$, or was computed at step $r+1$. As for the input $i_{\sigma(r)}$, either $\sigma(r)>r$, and then $i_{\sigma(r)}$ was computed at step $\sigma(r)$, or $\sigma(r)\leq r$, and then $\sigma(r)$ is the minimum of its block, because the blocks are cycled increasingly. Thus the equation at $r$ computes $v_r$, except for the values $i_c$ that we started with, for which the equation is a constraint. Thus $\#V_1(\sigma,A)$ is at most the number of choices for these $|\sigma|+1$ values, namely $N^{h(|\sigma|+1)}$.
\end{proof}

The key step is the removal of an interval block. Recall that any $\sigma\in NC(p)$ has a block of the form $b=\{k,k+1,\ldots,k+l-1\}$, as in the following picture, where $b=\{3,4,5\}$:
$$\begin{tikzpicture}[scale=0.9]
\foreach \x in {1,...,8} \node[below] at (\x,0) {$\x$};
\foreach \x in {1,...,8} \fill (\x,0) circle (1.5pt);
\draw (1,0) -- (1,1.2) -- (8,1.2) -- (8,0);
\draw (2,0) -- (2,0.9) -- (6,0.9) -- (6,0);
\draw[magenta,thick] (3,0) -- (3,0.6) -- (5,0.6) -- (5,0);
\draw[magenta,thick] (4,0) -- (4,0.6);
\draw (7,0) -- (7,0.6);
\end{tikzpicture}$$

For such a block we use the charge $\eta=|e_b|$, and we denote by $\sigma\setminus b\in NC(p-l)$ the partition obtained by removing $b$, the remaining positions being kept in cyclic order, so that $k-1$ is followed by $k+l$, with indices modulo $p$. With these conventions, we have:

\begin{lemma}
\label{lem:removal}
Let $\sigma\in NC(p)$ with $|\sigma|\geq2$, $b=\{k,\ldots,k+l-1\}$ a block, and assume $A_r=\theta_r$ for $r\in b$.
\begin{enumerate}
\item If $\theta^\eta=1$, then $\#V(\sigma,A)=N^h\#V(\sigma\setminus b,A)$.

\item If $\theta^\eta(x,0)=(x,0)$ implies $x=0$, then $\#V(\sigma,A)\leq\#V_{k+l}(\sigma\setminus b,A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $r=k,\ldots,k+l-2$ we have $\sigma(r)=r+1$, so the equations read $v_r=\theta_rv_{r+1}$, and the last equation of the block reads $v_{k+l-1}=\theta_{k+l-1}(i_k,j_{k+l})$. Thus, given $i_k$ and $j_{k+l}$, all the variables $v_k,\ldots,v_{k+l-1}$ are determined, and the only remaining condition is the consistency of $v_k$, namely:
$$(i_k,j_k)=\theta^\eta(i_k,j_{k+l})$$

Since $\sigma$ maps the complement of $b$ into itself, the only block variable used by the other equations is $j_k$, appearing in the equation $v_{k-1}=A_{k-1}(i_{\sigma(k-1)},j_k)$.

\medskip

(1) Here the consistency condition reads $j_k=j_{k+l}$, with $i_k$ free, so the equation for $k-1$ becomes the one in $V(\sigma\setminus b,A)$, and the solutions are those of $V(\sigma\setminus b,A)$, times $N^h$ choices for $i_k$.

\medskip

(2) Here we map a solution to the variables outside $b$, together with $y=j_k$, which gives an element of $V_{k+l}(\sigma\setminus b,A)$. This map is injective, because if two solutions have the same image, then the difference $x$ of their values of $i_k$ satisfies $(x,0)=\theta^\eta(x,0)$, so $x=0$, and the block variables are then determined by $i_k$ and $j_{k+l}$.
\end{proof}

We can now formulate and prove our main counting result, as follows:

\begin{theorem}
\label{thm:main}
Assume that $\theta\in GL_{2h}(\mathbb Z)$ is nondegenerate, of order $s$, and that $N$ is admissible. Then for any $\sigma\in NC(p)$ and any $e\in\{1,*\}^p$, we have $\Phi_n(\sigma,e)=1$ when all the blocks of $\sigma$ are balanced, and $\Phi_n(\sigma,e)\leq N^{-h}$ otherwise.
\end{theorem}

\begin{proof}
We use induction on $|\sigma|$, the case $|\sigma|=1$ being Theorem \ref{thm:oneblock}. For $|\sigma|\geq2$, pick an interval block $b$ of $\sigma$:

\medskip

(1) If $b$ is balanced, then $\theta^\eta=1$, and Lemma \ref{lem:removal} (1) gives $\Phi_n(\sigma,e)=\Phi_n(\sigma\setminus b,e)$, with $e$ restricted. We can conclude by induction, because $\sigma$ is balanced precisely when $\sigma\setminus b$ is.

\medskip

(2) If $b$ is not balanced, then $\theta^\eta\neq1$, and since $N$ is admissible, Lemma \ref{lem:removal} (2) and Lemma \ref{lem:crude} give $\#V(\sigma,e)\leq N^{h|\sigma|}$, and so $\Phi_n(\sigma,e)\leq N^{-h}$.
\end{proof}

Observe that the balanced terms are exactly $1$, at any admissible $N$. This exactness suggests looking for finite $N$ versions of our results, with explicit correction terms, as in \cite{bn1} for the transposition. When $N$ is not admissible, the above argument still works, with the unbalanced terms acquiring a constant, as follows:

\begin{proposition}
\label{prop:anyN}
Assume that $\theta\in GL_{2h}(\mathbb Z)$ is nondegenerate. Then there is a constant $K_p$, depending on $\theta$ and $p$, but not on $N$, such that for any $N\geq2$, any $\sigma\in NC(p)$ and any $e\in\{1,*\}^p$, we have $\Phi_n(\sigma,e)=1$ when all the blocks of $\sigma$ are balanced, and $\Phi_n(\sigma,e)\leq K_pN^{-h}$ otherwise.
\end{proposition}

\begin{proof}
For $\theta^\eta\neq1$, consider the $2h\times h$ integer matrix $Z_\eta$ formed by the first $h$ columns of $\theta^\eta-1$, which has rank $h$, by nondegeneracy. By using the Smith normal form of $Z_\eta$, with diagonal entries $\alpha_1,\ldots,\alpha_h\neq0$, the number of solutions $x\in\mathbb Z_N^h$ of $Z_\eta x=0$ is $\prod_i\gcd(\alpha_i,N)\leq\prod_i|\alpha_i|$. Let $K_p$ be the maximum of $1$ and of these products, over $|\eta|\leq p$ with $\theta^\eta\neq1$. The balanced parts of the proofs of Theorem \ref{thm:oneblock}, Lemma \ref{lem:removal} and Theorem \ref{thm:main} use no assumption on $N$, and in the unbalanced parts, the maps that we used become at most $K_p$-to-$1$, so we obtain the bound $K_pN^{-h}$.
\end{proof}

For admissible $N$, and in particular for all large primes, the estimate holds with constant $1$, by Theorem \ref{thm:main}. In the asymptotic setting, we obtain the main part of Theorem A, as follows:

\begin{theorem}
\label{thm:A}
If $\theta\in GL_{2h}(\mathbb Z)$ is nondegenerate, of order $s$, then for $\varphi=\varphi_\theta$ we have $\widetilde{W}/d\to\pi^s_t$, in $*$-moments, with $d\to\infty$, followed by $N\to\infty$, with $mn=t$.
\end{theorem}

\begin{proof}
By Proposition \ref{prop:anyN}, the numbers $\Phi_n$ are asymptotically free Bessel of order $s$, with $n=N^h$, so Theorem \ref{thm:criterion} applies, and gives the result.
\end{proof}

\section{Examples and computer checks}

In this section we discuss examples, and complete the proof of Theorem A. At $h=1$, with the matrices being those in the table from section 3, we have the following result:

\begin{theorem}
\label{thm:examples}
The transposition, and the maps $e_{ac}\to e_{-a-c,a}$, $e_{ac}\to e_{-c,a}$, $e_{ac}\to e_{a-c,a}$, $e_{ac}\to e_{a-c,a-2c}$ on $M_N(\mathbb C)$ produce the laws $\pi^s_t$ with $s=2,3,4,6,\infty$, with any $N$ being admissible for $s=2,3$, and any odd $N$ being admissible for $s=4,6$.
\end{theorem}

\begin{proof}
The transposition is nondegenerate, with any $N$ admissible, because $\theta(x,0)=(0,x)$. For $s=3,4,6$, the matrices in the table have characteristic polynomials $x^2+x+1$, $x^2+1$, $x^2-x+1$, so they have order $s$, and the eigenvalues of $\theta^k$ with $k\neq0(s)$ are roots of unity $\neq1$, so $\theta^k-1$ is invertible over $\mathbb Q$. As for admissibility, the first columns of the matrices $\theta^k-1$ with $k=1,\ldots,s-1$ are $(-1,-1),(-2,1)$ for $s=3$, then $(-1,-1),(-2,0),(-1,1)$ for $s=4$, and $(-1,-1),(-2,-1),(-2,0),(-1,1),(0,1)$ for $s=6$, so the equations $\theta^k(x,0)=(x,0)$ have only the solution $x=0$, for any $N$ at $s=3$, and for $N$ odd at $s=4,6$. Finally, the cat map has trace $3$ and determinant $1$, so its eigenvalues are $(3\pm\sqrt5)/2$, which are not roots of unity, and so $\theta^k-1$ is invertible for any $k\neq0$. Thus Theorem \ref{thm:A} applies, and gives the result.
\end{proof}

Regarding the cat map, which produces $\pi^\infty_t$, recall that this is the classical example of a chaotic map of the torus $\mathbb R^2/\mathbb Z^2$, stretching the unit square into the parallelogram shown below, which is then cut and reassembled modulo $\mathbb Z^2$, and that over $\mathbb Z_N$ it has finite order, growing with $N$, so that the order $s=\infty$ is only reached in the limit:
$$\begin{tikzpicture}[scale=1.2]
\draw[black!25] (0,0) grid (3,2);
\draw[thick,magenta,fill=magenta!10] (0,0) -- (2,1) -- (3,2) -- (1,1) -- cycle;
\draw[thick] (0,0) rectangle (1,1);
\node[below left] at (0,0) {$0$}; \node[below] at (1,0) {$1$};
\node[below right] at (2,1) {$(2,1)$}; \node[above left] at (1,1) {$(1,1)$}; \node[above right] at (3,2) {$(3,2)$};
\end{tikzpicture}$$

The cat map is the square of the Fibonacci matrix $F=\begin{pmatrix}1&1\\1&0\end{pmatrix}$, so its powers are given by Fibonacci numbers, and its order over $\mathbb Z_N$ is related to the Pisano period of $N$, namely the period of the Fibonacci sequence modulo $N$. Here are the orders of the cat map over $\mathbb Z_N$, for the first primes, as computed by the program catmap.py:
$$\begin{array}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
N&2&3&5&7&11&13&17&19&23&29&31\\
\hline
{\rm order}&3&4&10&8&5&14&18&9&24&7&15\\
\hline
\end{array}$$

As for the admissible values of $N$, these can be described as well by using the Fibonacci numbers $F_k$, and the Lucas numbers $L_k$, given by $L_0=2$, $L_1=1$, and $L_{k+1}=L_k+L_{k-1}$, as follows:

\begin{proposition}
\label{prop:catmap}
For the cat map $\theta$ we have $\det(\theta^k-1)=-5F_k^2$ for $k$ even, and $\det(\theta^k-1)=-L_k^2$ for $k$ odd. Thus, any $N$ prime to $5F_2F_4\ldots F_{2p}$ is admissible, at order $p$.
\end{proposition}

\begin{proof}
Since $\det\theta=1$, we have $\det(\theta^k-1)=2-Tr(\theta^k)$. Now since $\theta=F^2$, the eigenvalues of $\theta$ are $g^{\pm2}$, with $g=(1+\sqrt5)/2$, so $Tr(\theta^k)=g^{2k}+g^{-2k}=L_{2k}$. By using the identities $L_{2k}=5F_k^2+2(-1)^k$ and $L_k^2=5F_k^2+4(-1)^k$ we obtain the formula of $\det(\theta^k-1)$. Since $F_{2k}=F_kL_k$, and since $\theta^{-k}-1=-\theta^{-k}(\theta^k-1)$, we conclude that for $N$ prime to $5F_2F_4\ldots F_{2p}$, the matrices $\theta^k-1$ with $0<|k|\leq p$ are invertible over $\mathbb Z_N$, so $N$ is admissible.
\end{proof}

In order to deal with arbitrary values of $s\in\mathbb N$, we must go to $h>1$, and we will do this by using the minimal polynomial of $2\cos(2\pi/s)$. Before discussing this, let us mention that our results were checked on computer, with the programs in the code folder, written in Python, as follows:

\medskip

(1) The program exactcount.py checks Theorem \ref{thm:main} at small $N$, by brute force counting over $\mathbb Z_N$, and the program composite.py shows that for the order $3$ map, with $N$ divisible by $3$, where $\theta-1$ is not invertible over $\mathbb Z_N$, the unbalanced terms are of order $3N^{-2}$, instead of $N^{-2}$, as for the other values of $N$.

\medskip

(2) The programs linear.py and blocks.py check the free Bessel asymptotics of the numbers $\Phi_n$, in the large $N$ limit, by computing numerically, with tolerance $10^{-8}$, the ranks of the corresponding linear systems, for all $\sigma\in NC(p)$ and $e\in\{1,*\}^p$, for the matrices from the table below.

\medskip

(3) The program montecarlo.py simulates the matrices $\widetilde{W}$, and for $s=3$, with $N=7$ and $d=350$, gives the first $*$-moments of $\pi^3_1$, up to finite size effects.

\medskip

The computations in (2) were done as follows, with the $h=1$ matrices for $s=5,7,8,12$ being the real matrices $\begin{pmatrix}0&1\\-1&2\cos(2\pi/s)\end{pmatrix}$, which are not integral, with the integral matrices $\theta_s$ for $h=2,3$ being those from Theorem \ref{thm:companion} below, checked with the program integral.py, and with $diag(1,-1)$, which is degenerate, and the transposition tested against $\pi^3$, being used as controls, in linear.py, both producing mismatches, as they should:
$$\begin{array}{|c|c|c|c|}
\hline
s&\theta&h&{\rm orders\ checked}\\
\hline
3&e_{ac}\to e_{-a-c,a}&1&p\leq9\\
\hline
4,6&e_{ac}\to e_{-c,a},e_{a-c,a}&1&p\leq8\\
\hline
5,7,8,12&{\rm real\ matrices}&1&p\leq7\\
\hline
5,8,10,12&\theta_s&2&p\leq8\\
\hline
7,9&\theta_s&3&p\leq8\\
\hline
\infty&{\rm cat\ map}&1&p\leq7\\
\hline
\end{array}$$

In order to deal with arbitrary values of $s\geq3$, we will use the minimal polynomials $P_s$ of the algebraic integers $2\cos(2\pi/s)$. These polynomials have degree $h$, equal to half the number of integers in $\{1,\ldots,s\}$ which are prime to $s$, and for small values of $s$ they are as follows, as computed by the program integral.py:
$$\begin{array}{|c|c|c|}
\hline
s&P_s(x)&h\\
\hline
3,4,6&x+1,\ x,\ x-1&1\\
\hline
5,10&x^2+x-1,\ x^2-x-1&2\\
\hline
8,12&x^2-2,\ x^2-3&2\\
\hline
7&x^3+x^2-2x-1&3\\
\hline
9&x^3-3x+1&3\\
\hline
11&x^5+x^4-4x^3-3x^2+3x+1&5\\
\hline
\end{array}$$

As an illustration, at $s=5$ the companion matrix of $P_5$ is $T=\begin{pmatrix}0&1\\1&-1\end{pmatrix}$, so that $Ta=(a_2,a_1-a_2)$, and the map $e_{ac}\to e_{Ta-c,a}$ on the matrix units of $M_{N^2}(\mathbb C)$, with indices $a,c\in\mathbb Z_N^2$, is given by the following formula:
$$e_{(a_1,a_2),(c_1,c_2)}\to e_{(a_2-c_1,a_1-a_2-c_2),(a_1,a_2)}$$

Getting back now to theory, we can deal with all values of $s\geq3$, and complete the proof of Theorem A, by using the following matrices, which extend the $h=1$ examples for $s=3,4,6$, where $T=-1,0,1$:

\begin{theorem}
\label{thm:companion}
For $s\geq3$, let $T\in M_h(\mathbb Z)$ be the companion matrix of the minimal polynomial of $2\cos(2\pi/s)$, and $\theta_s=\begin{pmatrix}0&1\\-1&T\end{pmatrix}\in GL_{2h}(\mathbb Z)$. Then $\theta_s$ is nondegenerate, of order $s$, and $\varphi_{\theta_s}(e_{ac})=e_{Ta-c,a}$ permutes the matrix units, for any $N$. Thus, $\varphi_{\theta_s}$ produces the law $\pi^s_t$.
\end{theorem}

\begin{proof}
The characteristic polynomial of $\theta_s$ is $\det(x^2-xT+1)=\prod_c(x^2-cx+1)$, with the product over the conjugates $c=2\cos(2\pi k/s)$ of $2\cos(2\pi/s)$, and since the roots of $x^2-cx+1$ are $e^{\pm2\pi ik/s}$, this is the $s$-th cyclotomic polynomial. Thus $\theta_s$ is diagonalizable, with the primitive $s$-th roots of unity as eigenvalues, so it has order $s$, and for $k\neq0(s)$ the matrix $\theta_s^k-1$ is invertible, so $\theta_s$ is nondegenerate. Also, $\theta_s(c,d)=(d,Td-c)$, so $\theta_s(c,d)=(a,b)$ means $d=a$ and $b=Ta-c$, which gives the formula of $\varphi_{\theta_s}$. Thus Theorem \ref{thm:A} applies, and gives the result.
\end{proof}

\section{Monomial linear transpositions}

We discuss here an extension of the above, to the monomial case, which covers as well the cheap answer from section 2, and the twisted transposition. Let $\theta\in GL_{2h}(\mathbb Z)$ as before, and $\lambda\in\mathbb Z^{2h}$. Given $q\in\mathbb N$ with $q|N$, we set $w=e^{2\pi i/q}$, and we consider the character $\chi(v)=w^{\lambda\cdot v}$ of $\mathbb Z_N^h\times\mathbb Z_N^h$. We use the following construction:

\begin{definition}
The monomial transposition associated to $(\theta,\lambda)$ is the map $\varphi_{\theta,\lambda}:M_n(\mathbb C)\to M_n(\mathbb C)$ whose matrix is the monomial unitary $U$ given by $U(e_v)=\chi(v)e_{\theta(v)}$. That is, $\varphi_{\theta,\lambda}(e_{ac})=\sum_{bd}\chi(c,d)e_{bd}$, with the sum over $(b,d)$ such that $\theta(c,d)=(a,b)$.
\end{definition}

The powers of $U$ are given by $U^k(e_v)=w^{\lambda_k\cdot v}e_{\theta^k(v)}$, with $\lambda_0=0$, and with $\lambda_k$ defined for any $k\in\mathbb Z$ by $\lambda_{k+l}=\lambda_k\theta^l+\lambda_l$, so that $\lambda_k=\lambda(1+\theta+\ldots+\theta^{k-1})$ for $k\geq0$, and $\lambda_{-k}=-\lambda_k\theta^{-k}$. We define the order $s\in\{1,2,\ldots,\infty\}$ of $(\theta,\lambda)$ as the smallest $k\geq1$ such that $\theta^k=1$ over $\mathbb Z$, and $\lambda_k=0(q)$. This is a multiple of the order of $\theta$, it does not depend on $N$, and we have $\{k\in\mathbb Z|\theta^k=1,\lambda_k=0(q)\}=s\mathbb Z$, by the above cocycle rule. Over $\mathbb Z_N$, the order of $U$ can be smaller. The main examples, at $h=1$, are as follows:

\medskip

(1) For $\lambda=0$ we obtain the linear transpositions, with $s$ being the order of $\theta$.

\medskip

(2) For $\theta=1$ and $\lambda=(1,0)$ we have $\varphi(A)=Tr(DA)1$, with $D=diag(w^a)$, and $s=q$.

\medskip

(3) For $\theta$ the transposition and $\lambda=(0,1)$ we have $\varphi(e_{ac})=w^ae_{ca}$, and so $\varphi(A)=A^tD$. Here $\lambda_2=(1,1)$, so $\lambda_{2k}=(k,k)$, and $s=2q$.

\medskip

Thus, the monomial transpositions unify the various constructions discussed so far, as follows, with the twisted transposition acting on pairs of matrix units, with phases, as indicated on the right, so that $\varphi^2(e_{ac})=w^{a+c}e_{ac}$:
$$\begin{tikzpicture}[scale=1]
\node (T) at (0,1.5) {$\varphi_{\theta,\lambda}$};
\node (L) at (-2.6,0) {$\varphi_\theta$};
\node (C) at (0,0) {$Tr(D\,\cdot)1$};
\node (W) at (2.6,0) {$(\cdot)^tD$};
\draw[->,magenta] (T) -- node[left] {$\lambda=0\ $} (L);
\draw[->,magenta] (T) -- node[right] {$\theta=1$} (C);
\draw[->,magenta] (T) -- node[right] {\ \small transposition} (W);
\node (P) at (6,0.75) {$e_{ac}$};
\node (Q) at (9,0.75) {$e_{ca}$};
\draw[->,magenta] (P) to[bend left=25] node[above] {$w^a$} (Q);
\draw[->,magenta] (Q) to[bend left=25] node[below] {$w^c$} (P);
\end{tikzpicture}$$

In order to formulate our result, we will need the following notion, extending the nondegeneracy notion from section 3:

\begin{definition}
We call $(\theta,\lambda)$ nondegenerate when $\theta$ is nondegenerate, and for any $k$ with $\theta^k=1$ and $\lambda_k\neq0(q)$, the first $h$ coordinates of $\lambda_k$ are not all $0$ modulo $q$.
\end{definition}

In the above examples (1,2,3) this condition holds, for $\theta$ nondegenerate, because in (2) we have $\lambda_k=(k,0)$, and in (3) we have $\lambda_{2k}=(k,k)$. On the other hand, for $\theta=1$ and $\lambda=(0,1)$ we have $\varphi(A)=Tr(A)D$, which is degenerate, of order $s=q$, and here the result below fails. Indeed, we have $\widetilde{W}=(\sum_aW_{(aa)})\otimes D$, so at fixed $n$ the limit of $\widetilde{W}/d$ is $P\otimes D$, with $P$ free Poisson of parameter $t=mn$, and so $tr(aa^*)=t+t^2$, instead of $t$, for $q\geq2$. As in Proposition \ref{prop:count}, we have the following formula, now with phases:

\begin{proposition}
\label{prop:phases}
For $\varphi=\varphi_{\theta,\lambda}$ we have the following formula,
$$\Phi_n(\sigma,e)=N^{-h(|\sigma|+1)}\sum_{v\in V(\sigma,e)}\prod_r\omega_r$$
where $V(\sigma,e)$ is the set from Proposition \ref{prop:count}, and with the phases being $\omega_r=\chi(i_{\sigma(r)},j_{r+1})$ if $e_r=1$, and $\omega_r=\overline{\chi}(v_r)$ if $e_r=*$.
\end{proposition}

\begin{proof}
We have $\Lambda_{ab,cd}=\chi(c,d)\delta((a,b)=\theta(c,d))$, and $\Lambda^*_{ab,cd}=\overline{\Lambda}_{cd,ab}=\overline{\chi}(a,b)\delta((c,d)=\theta(a,b))$. Thus the product in the definition of $\Phi_n$ is nonzero precisely when $v\in V(\sigma,e)$, and in this case it equals $\prod_r\omega_r$.
\end{proof}

Observe that the phase $\omega_r$ is the coefficient in $U^{e_r}(e_{u_r})=\omega_re_{v_r}$, with $u_r=(i_{\sigma(r)},j_{r+1})$ being the input of the factor $r$. With this remark, we can now formulate and prove our main counting result, in the monomial setting:

\begin{theorem}
\label{thm:monomial}
Assume that $(\theta,\lambda)$ is nondegenerate, and that $N$ is admissible for $\theta$, with $q|N$. Then for any $\sigma\in NC(p)$ and any $e\in\{1,*\}^p$, we have
$$\Phi_n(\sigma,e)=\prod_{b\in\sigma}\delta(|e_b|=0(s))$$
when $\theta^{|e_b|}=1$ for any block $b$, and $|\Phi_n(\sigma,e)|\leq N^{-h}$ otherwise.
\end{theorem}

\begin{proof}
If some block has $\theta^{|e_b|}\neq1$, Theorem \ref{thm:main} gives $|\Phi_n(\sigma,e)|\leq N^{-h(|\sigma|+1)}\#V(\sigma,e)\leq N^{-h}$. Assume now that $\theta^{|e_b|}=1$ for any block $b$, and let $b=\{k,\ldots,k+l-1\}$ be an interval block, with charge $\eta$. As in the proof of Lemma \ref{lem:removal} (1), the block variables are determined by $u=(i_k,J)$, where $J=j_k=j_{k+l}$, and $i_k$ is free. By the above remark, the product of the phases over $b$ is the coefficient in the following formula:
$$U^{e_k}\ldots U^{e_{k+l-1}}(e_u)=U^\eta(e_u)=w^{\lambda_\eta\cdot u}e_u$$

When $\eta=0(s)$, we have $\lambda_\eta=0(q)$, so this coefficient is $1$, and summing over $i_k$ gives a factor $N^h$. Otherwise, $\lambda_\eta\neq0(q)$, so the first $h$ coordinates of $\lambda_\eta$ are not all $0$ modulo $q$, so summing over $i_k$ gives $0$. Since the phase of the factor $k-1$ involves $j_k=j_{k+l}$, as it should in $\sigma\setminus b$, we obtain:
$$\Phi_n(\sigma,e)=\delta(\eta=0(s))\Phi_n(\sigma\setminus b,e)$$

For $|\sigma|=1$, the solutions are given by $v_1\in\mathbb Z_N^h\times\mathbb Z_N^h$, arbitrary, and summing $w^{\lambda_\eta\cdot v_1}$ over them gives $N^{2h}\delta(\eta=0(s))$. Thus we obtain the formula in the statement, by induction.
\end{proof}

We have checked this result with the program monomial.py, which also shows that the formula fails in some degenerate cases, such as $\varphi(A)=Tr(A)D$. Also, the programs twisted.py and twistedexact.py check the case of the twisted transposition. Now by putting everything together, we obtain the following result, which is Theorem B:

\begin{theorem}
\label{thm:B}
If $(\theta,\lambda)$ is nondegenerate, of order $s$, then for $\varphi=\varphi_{\theta,\lambda}$ we have $\widetilde{W}/d\to\pi^s_t$, in $*$-moments, with $d\to\infty$, followed by $N\to\infty$ over the multiples of $q$, with $mn=t$. In particular, the twisted transposition $\varphi(A)=A^tD$ produces $\pi^{2q}_t$, and the map $\varphi(A)=Tr(DA)1$ produces $\pi^q_t$.
\end{theorem}

\begin{proof}
If $\eta=0(s)$ then $\theta^\eta=1$, so Theorem \ref{thm:monomial} shows that the numbers $\Phi_n$ are asymptotically free Bessel of order $s$, with the admissibility assumption there being removable, because the part of the proof dealing with blocks having $\theta^\eta=1$ only uses $q|N$, and the remaining terms are bounded in absolute value by Proposition \ref{prop:anyN}. Thus Theorem \ref{thm:criterion} gives the result. As for the examples, these are (2) and (3) above, with the transposition being admissible for any $N$, and with $\theta=1$ having no unbalanced blocks.
\end{proof}

\end{document}